\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\by}[1]{\overset{\raisebox{1.6pt}{\text{\tiny #1}}}}
\newcommand{\byw}[1]{\overset{\raisebox{1.6pt}{\makebox[3.1em]{\text{\tiny #1}}}}}
\hypersetup{pdftitle={An almost additive arithmetic function at infinite distance from every additive function},pdfauthor={David Turturean}}

\begin{document}

\title[An almost additive arithmetic function at infinite distance]{An almost additive arithmetic function\\ at infinite distance from every additive function}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
We answer a question of Kochanek by constructing a function $f\colon\mathbb{N}\to\mathbb{R}$ satisfying
\[
|f(xy)-f(x)-f(y)|\le 1
\]
for all coprime $x,y$, yet lying at infinite distance from every additive arithmetic function. The construction uses Ribe's functional.

On the integers whose prime divisors lie among $n\ge 2$ fixed primes, every function satisfying the same inequality lies within a bounded distance of an additive function. We prove that the smallest universal bound $C_n$ satisfies
\[
\log_2 n\le C_n\le 2\lceil\log_2 n\rceil+1.
\]
\end{abstract}

\maketitle

\section*{AI disclosure}

{\setlength{\emergencystretch}{2.5em}
The theorems of this paper and their proofs were obtained using \mbox{GPT-6.3-Astra}, except the upper
bound $(2\lceil\log_2n\rceil+1)\eps$ of Theorem~\ref{thm:n-primes} and its proof, which Claude Fable~5.2
found while checking the earlier bound $(4\lceil\log_2n\rceil+1)\eps$. The text was written by Claude
Fable~5.2 and Claude Opus~5.5, which also wrote out the proofs in full, added the case $n=1$ of the
second statement of Theorem~\ref{thm:n-primes}, and worked out, in Section~\ref{sec:intro}, the
comparisons with earlier work and, in Section~\ref{sec:mult}, the consequences for the statements of
Kochanek's papers \cite{K09,K11}. David Turturean is responsible for the paper.\par}

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

A function $h\colon\N\to\R$ on the positive integers is \emph{additive} if
\begin{equation}\label{eq:additive}
h(xy)=h(x)+h(y)\qquad\text{for all coprime }x,y\in\N.
\end{equation}
Kochanek \cite[p.~87]{K08} asked in 2008 whether a function $f\colon\N\to\R$ that satisfies, for a fixed
$\eps\ge0$,
\begin{equation}\label{eq:almost}
\abs{f(xy)-f(x)-f(y)}\le\eps\qquad\text{for all coprime }x,y\in\N
\end{equation}
is ``approximately equal'' to an additive function, and called the question a ``natural stability
question''.

Kochanek's later papers call a function that satisfies \eqref{eq:almost} for
some $\eps\ge0$ \emph{almost additive} \cite[p.~144]{K09}, \cite[p.~83]{K11}.

The \emph{distance} between two real functions on a set is the supremum of the absolute value of
their difference on the set.

Kochanek's 2008 paper proves that a function $f$ with
\eqref{eq:almost} lies at distance at most $\eps$ from a real multiple of the logarithm if
${\liminf_{x\to\infty}(f(x+1)-f(x))\ge0}$ \cite[Theorem~1]{K08}. The same paper proves that a
function $f$ with \eqref{eq:almost} lies at distance at most $3\eps$ from the additive function
that agrees with $f$ on the prime powers if $\abs{f(qx)-f(q)-f(x)}$, for a prime power $q$ and an integer
$x$ coprime to $q$, tends to $0$ uniformly in $q$ as the number of distinct prime divisors of $x$ tends to infinity
\cite[Theorem~2 and its proof]{K08}.

Theorem~1.5 of Kochanek's 2009 paper \cite{K09} states that every $f$ with \eqref{eq:almost} lies within $K\eps$ of an
additive function, where $K<45$ is the constant of the theorem of Kalton and Roberts on nearly
additive set functions \cite[Theorem~4.1]{KR}. Ho and Kania prove the theorem of Kalton and Roberts with the constant
$374167/20000<18.71$ \cite[Theorem~A]{HK}.

Schinzel pointed out an error in the proof of
\cite[Proposition~1.4]{K09}, on which the proof of Theorem~1.5 rests, as the corrigendum of 2011
reports \cite[p.~83]{K11}.

The corrigendum proves that every $f$ with \eqref{eq:almost} that also satisfies
$\abs{f(x)-f(y)}\le2\eps$ for all $x,y\in\N$ with the same prime divisors lies within $K^*\eps$ of
an additive function, with an absolute constant $K^*\le89/2$ \cite[Theorem~1.9]{K11}, and leaves the
general case as an open question \cite[p.~90]{K11}. Sikorska's survey lists the question as
Problem~3.2 \cite[p.~252]{S15}.

\noindent\begin{minipage}[t]{\textwidth}
\setlength{\parindent}{\normalparindent}\linespread{1.08}\selectfont
In the corrigendum the inequality \eqref{eq:almost} is also numbered (1.2), an additive
function is called an additive arithmetic function, and the question has a bound on the distance in
place of ``approximately equal'':
\begin{center}
\setlength{\fboxsep}{7pt}%
\fbox{\begin{minipage}{0.86\textwidth}
\textbf{Question of \cite[p.~90]{K11}.} ``Assume that $f\colon\N\to\R$ satisfies (1.2) with some
$\eps\ge0$. Does there exist an additive arithmetic function $\widetilde f\colon\N\to\R$ such that
$\abs{f(x)-\widetilde f(x)}\le L\eps$ for $x\in\N$, where $L<\infty$ is an absolute constant?''
\end{minipage}}
\end{center}
\end{minipage}
\vspace{5pt}

The answer is negative, since the distance to every additive function can be infinite.

\begin{theorem}\label{thm:main}
There is a function $f\colon\N\to\R$ with $f(1)=0$ and $f(p^j)=0$ for every prime $p$ and every
integer $j\ge1$ such that
\[
\abs{f(xy)-f(x)-f(y)}\le1\qquad\text{for all coprime }x,y\in\N
\]
and $\sup_{x\in\N}\,\abs{f(x)-h(x)}=\infty$ for every additive function $h\colon\N\to\R$.
\end{theorem}

For a function $f$ as in Theorem~\ref{thm:main}, the additive function that agrees with $f$ on the
prime powers is the zero function, and $f$ is unbounded, by the theorem with $h=0$.

For every $\eps>0$ the function $\eps f$ satisfies \eqref{eq:almost} and lies at infinite distance
from every additive function, so no constant $L$ has the property of the question.

The function of Theorem~\ref{thm:main} is built from functions $f_B\colon\N\to\R$, one for each finite set $B$ of primes.
Let $B$ be a set of $n$ primes. For $x\in\N$ and an integer
$j\ge1$ let $c_j(x)$ be the proportion of the primes of $B$ whose exponent in $x$ is exactly $j$.

Let $F_B(x)=-\sum_jc_j(x)\log_2c_j(x)$, the sum
over the $j\ge1$ with $c_j(x)>0$. When every prime of $B$ divides $x$, the number $F_B(x)$ is the
entropy, in bits, of the exponent in $x$ of a prime drawn uniformly from $B$.

Ribe's functional on the finitely supported sequences of $\ell_1$ \cite{Ribe}, in the form of Cabello S\'anchez
\cite[Example~9]{CS}, takes the value $s\ln\,\abs s-\sum_jt_j\ln\,\abs{t_j}$ at a sequence
$(t_j)_{j\ge1}$ of real numbers with sum $s$, where $0\ln0=0$. At a sequence of nonnegative numbers
with sum $1$ the value is $\sum_{j\,:\,t_j>0}t_j\ln(1/t_j)$, so on the integers $x$ divisible by every
prime of $B$ the number $F_B(x)$ is $1/{\ln2}$ times the value of Ribe's functional at the vector
$c(x)=(c_j(x))_{j\ge1}$.

For coprime $x$ and $y$ the proportions add,
$c_j(xy)=c_j(x)+c_j(y)$, and the number $F_B(x)+F_B(y)-F_B(xy)$ lies between $0$ and $1$
(Lemma~\ref{lem:loss}). The upper bound is Ribe's inequality for the function $t\ln\,\abs t$ \cite{Ribe}, in the form of \cite[Lemma~8]{CS}, applied to $c_j(x)$ and $c_j(y)$ and summed over $j$.

Let $f_B$ be the function that equals $2F_B-1$ on the integers divisible by at least one prime of
$B$ and $0$ on the other integers.

When a prime of $B$ divides $x$ and a prime of $B$ divides $y$, the difference
$f_B(xy)-f_B(x)-f_B(y)$ equals $1-2\bigl(F_B(x)+F_B(y)-F_B(xy)\bigr)$, and in every other case the
difference is $0$, so $\abs{f_B(xy)-f_B(x)-f_B(y)}\le1$ for all coprime $x,y$
(Lemma~\ref{lem:defect}).

Let $f_B^*$ be $f_B$ minus the additive function that agrees with $f_B$ on the prime powers. The
function $f_B^*$ vanishes at the prime powers, and
$f_B^*(xy)-f_B^*(x)-f_B^*(y)=f_B(xy)-f_B(x)-f_B(y)$ for all coprime $x,y$
(Lemma~\ref{lem:normalized}).

The function $f$ of Theorem~\ref{thm:main} is the sum
$\sum_{k\ge1}2^{-k}f_{B_k}^*$ over pairwise disjoint sets $B_k$ of $2^{4^k}$ primes. At every
integer only finitely many terms of the sum are nonzero, since $f_{B_k}^*$ vanishes at the integers with no prime divisor in $B_k$ (Lemma~\ref{lem:normalized}).

The weights $2^{-k}$ have sum $1$, so
$\abs{f(xy)-f(x)-f(y)}\le1$ for all coprime $x,y$.

On the integers all of whose prime divisors lie in $B_k$, every term of the sum defining $f$ except the $k$th
vanishes (Lemma~\ref{lem:normalized}), and on these integers $f_{B_k}$ lies at distance at least $\log_22^{4^k}=4^k$ from every additive function
(Proposition~\ref{prop:lower}). Since $f_{B_k}^*$ differs from $f_{B_k}$ by an additive function,
$f$ lies at distance at least $2^{-k}\cdot4^k=2^k$ from every additive function, for every $k\ge1$.

Theorem~\ref{thm:main} has a precedent for convex functions. On the simplex of the nonnegative
sequences of sum $1$ in $\ell_1$, let $\Phi(c)=-\sum_jc_j\log_2c_j$ at the finitely supported points
$c=(c_j)_{j\ge1}$ and $\Phi(c)=0$ at the other points, as in \cite[formula~(1)]{CCP}.

Cabello S\'anchez, Castillo and Papini obtain
$\Phi$ from Ribe's functional and state that
${\Phi(tc+(1-t)c')\le t\,\Phi(c)+(1-t)\,\Phi(c')+1}$ for all points $c,c'$ of the simplex and all
$0\le t\le1$, and that $\Phi$ lies at infinite distance from every convex function on the simplex
\cite[Section~1, formula~(1)]{CCP}. On the integers $x$ divisible by every prime of $B$ the number
$F_B(x)$ is $\Phi(c(x))$.

Ribe's functional is quasilinear \cite[Example~9(a)]{CS}, that is, it is homogeneous and its value at
a sum of two vectors differs from the sum of its two values by at most a constant multiple of the sum
of the two norms. Kalton \cite[Theorem~4.6]{Kal}, Ribe \cite{Ribe} and Roberts \cite{Rob} each proved
that $\ell_1$ carries a quasilinear functional whose difference from every linear functional is
unbounded on the unit ball, as reported in \cite[Section~1]{CCP}.

Brudnyi and Kalton use the function
$\frac12\sum_jc_j\log_2c_j$ of the points $c$ of a simplex and remark that this function ``was
essentially first considered in this context (in an equivalent formulation) by Ribe''
\cite[(3.4), in the proof of Theorem~3.1]{BK}. On the integers
$x$ divisible by every prime of $B$ the number $F_B(x)$ is $-2$ times the value of this function at
$c(x)$.

The induction in the proof of \cite[Theorem~2]{K08}, on p.~92, uses only the inequality
\eqref{eq:almost} among the hypotheses of that theorem. For every $f$ with \eqref{eq:almost} and the additive
function $h$ that agrees with $f$ on the prime powers, the induction gives $\abs{f(x)-h(x)}\le(n-1)\eps$ at every
integer $x\ge2$ with at most $n$ distinct prime divisors.

A function $h\colon S\to\R$ on a set $S$ of positive integers that is closed
under multiplication is \emph{additive on $S$} if $h(xy)=h(x)+h(y)$ for all coprime $x,y\in S$. Since $\abs{f(1)}\le\eps$ by
\eqref{eq:almost} with $x=y=1$, on the set $S$ of the integers whose prime divisors lie among $n\ge2$ fixed primes
the question has a positive answer with functions additive on $S$ and the constant $n-1$ in place of $L$.

By Theorem~\ref{thm:n-primes} the best constant for these integers, the infimum of the numbers that can take the
place of $L$ for them, is of order $\log n$. The best constant depends only on $n$, since a bijection between two sets of $n$ primes
extends to a bijection between the integers they generate that preserves products and coprimality.

\needspace{7\baselineskip}
\begin{theorem}\label{thm:n-primes}
Let $n\ge1$, let $p_1,\dots,p_n$ be distinct primes, and let $S$ be the set of the integers
$\prod_{i=1}^np_i^{e_i}$ with integers $e_i\ge0$. For every $\eps\ge0$ and every $f\colon S\to\R$
with $\medmuskip=4mu plus 2mu minus 4mu\relax\abs{f(xy)-f(x)-f(y)}\le\eps$ for all coprime $x,y\in S$ there is a function $h$ additive on
$S$ with
\[
\abs{f(x)-h(x)}\le(2\lceil\log_2n\rceil+1)\,\eps\qquad\text{for all }x\in S.
\]
There is a function $f\colon S\to\R$ with $\abs{f(xy)-f(x)-f(y)}\le1$ for all coprime $x,y\in S$
such that every function $h$ additive on $S$ satisfies
$\sup_{x\in S}\,\abs{f(x)-h(x)}\ge\max(1,\log_2n)$.
\end{theorem}

The constant $n-1$ of the induction is smaller than $2\lceil\log_2n\rceil+1$ for $2\le n\le7$ and for $n=9$, equal to it for $n=8$ and $n=10$, and larger for $n\ge11$.

As $n\to\infty$ the limit points of the best constant divided by $\log_2n$ lie between $1$ and $2$, and which numbers they are is open.

The second statement of Theorem~\ref{thm:n-primes} holds for $n=1$ with the constant function $1$, since
every function additive on $S$ vanishes at the integer $1$. For $n\ge2$ the statement holds with the
restriction to $S$ of the function $f_B$ for $B=\{p_1,\dots,p_n\}$.

In each of the $n$ integers $(p_1\cdots p_n)^j$ with $1\le j\le n$ all primes of $B$ have the same
exponent, so $F_B=0$ and $f_B=-1$ at these integers. In each of the $n$ integers obtained from
$p_1p_2^2\cdots p_n^n$ by the cyclic shifts of the exponents the primes of $B$ have the $n$
exponents $1,\dots,n$, so $F_B=\log_2n$ and $f_B=2\log_2n-1$ at these integers.

Each prime power $p_i^{\,j}$ with $1\le i,j\le n$ occurs in the
factorization of exactly one integer of each of the two families of $n$ integers, so a function $h$ additive on
$S$ has the same sum over the first family as over the second. Since the sums of $f_B$ over the two
families differ by $2n\log_2n$, the inequality $\abs{f_B-h}\ge\log_2n$ holds at one of the $2n$ integers
(Proposition~\ref{prop:lower}, with $h$ extended to an additive function on $\N$ as in the proof of Theorem~\ref{thm:n-primes}).

In the first family the vector $c(x)$ of the integer $x=(p_1\cdots p_n)^j$ is the $j$th unit vector of $\ell_1$, and in the second family every vector $c(x)$ is the average of the first $n$ unit vectors. Kalton makes the comparison of the unit vectors with their average for the functional whose value at a finitely supported sequence $c$ of nonnegative numbers is $\sum_i\tilde c_i\log i$, with $\tilde c$ the decreasing rearrangement of $c$ \cite[p.~268 and the proof of Theorem~4.6]{Kal}.

The same comparison gives the lower bound $\frac14\log_2n$ for the distance from the function $\frac12\sum_jc_j\log_2c_j$ of \cite[(3.4)]{BK} to the affine functions on the simplex with $n$ vertices \cite[proof of Theorem~3.1]{BK}, and the lower bound $\frac12\ln n$ for the distance from Ribe's functional to the linear functionals on the unit ball of $\ell_1^n$ \cite[Example~9(b)]{CS}. At the vectors $c(x)$ of the integers $x$ divisible by every prime of $B$ the function $f_B+1$ is $-4$ times this function and $2/{\ln2}$ times Ribe's functional. For $f_B$ these two lower bounds therefore become $\log_2n$, the bound that Proposition~\ref{prop:lower} proves with the additive functions of the integer $x$ in place of the affine functions of the vector $c(x)$.

For the first statement of Theorem~\ref{thm:n-primes} let $f$ and $\eps$ be as there, fix an integer $m\ge1$,
and read $f$, on the integers of $S$ with exponents at most $m$, as a function of the exponent vector
$(e_1,\dots,e_n)$. The functions additive on $S$ become the sums $\sum_{i\,:\,e_i\ge1}\alpha_i(e_i)$ with real
numbers~$\alpha_i(j)$.

By a duality, the smallest distance $d$ from $f$ to these sums, if positive, is the absolute value of
$\tau_+\E_Pf-\tau_-\E_Qf$ for some weights $\tau_+\ge\tau_-\ge0$ with $\tau_++\tau_-\le1$ and some probability
distributions $P$ and $Q$ on the exponent vectors with entries at most $m$, where $\E_Pf$ is the mean of $f$ under $P$ (Lemma~\ref{lem:duality}).
These weights and distributions satisfy the condition that, for every index $i$ and every $j$ with $1\le j\le m$, the weight $\tau_+$ times the probability under $P$ that $e_i=j$ equals the
weight $\tau_-$ times the probability under $Q$ that $e_i=j$.

For $\tau_-=0$ the weight $\tau_+$ is positive, since $d>0$, so by the condition of Lemma~\ref{lem:duality} every event $e_i=j$
with $j\ge1$ has probability $0$ under $P$. The distribution $P$ is therefore the point mass at the zero vector,
and $d\le\abs{f(1)}\le\eps$. Ho and Kania use the same argument for functions of sets \cite[p.~3]{HK}.

The exchange of the exponents of a set of primes between two integers changes the sum of the two values of $f$
by at most $4\eps$ (Lemma~\ref{lem:exchange}). When the two integers are independent samples of one
distribution, after the exchange they have the same distribution as each other, by the symmetry between
the two samples, so the exchange changes the mean of $f$ by at most $2\eps$. Caputo and Sinclair call this exchange a
recombination \cite[Section~1]{CaS}.

Distinct labels in $\{0,1\}^{\lceil\log_2n\rceil}$ for the $n$ primes give $\lceil\log_2n\rceil$ sets of primes,
the $\ell$th of them formed by the primes whose label has the digit $1$ in place $\ell$. For every two primes
one of these sets contains exactly one of the two. The exchanges at these sets are made one after the other, starting
from a distribution, each between two independent samples of the distribution reached before that exchange.

After
the exchanges at the first $\ell$ sets, the primes whose labels have the same first $\ell$ digits form a group, the
exponents in one group have the joint distribution they had at the start, and the exponents in different groups are
independent.

Two probability distributions have the same marginals if every single exponent $e_i$ has the same distribution
under both.

The product of the marginals of a distribution is the distribution with the same marginals under
which the exponents are independent.

After the last exchange every group has one prime, so the distribution reached is the product of the
marginals of the starting distribution. The mean of $f$ changes by at most $2\lceil\log_2n\rceil\eps$ in all
(Lemma~\ref{lem:halving}).

For $\tau_->0$ let $\theta=\tau_-/\tau_+$. By the condition of Lemma~\ref{lem:duality}, a vector drawn from the
product $\overline Q$ of the marginals of $Q$, with each exponent replaced by $0$ independently with probability $1-\theta$, is a
sample of the product $\overline P$ of the marginals of $P$. As a function of the probability $\theta$ of keeping an exponent, the mean of $f$ at this vector is additive up to the error $\eps$. The mean of $f$ under
$\overline P$ therefore differs from $\theta$ times the mean under $\overline Q$ by at most $(1+\theta)\eps$ (Lemma~\ref{lem:thinning}).

Lemma~\ref{lem:halving} for $P$ and for $Q$, Lemma~\ref{lem:thinning} and $\tau_+(1+\theta)=\tau_++\tau_-$ give
\[
d\le(2\lceil\log_2n\rceil+1)(\tau_++\tau_-)\eps\le(2\lceil\log_2n\rceil+1)\eps.
\]

Sums nearest to $f$, one for each $m$, have numbers $\alpha_i(j)$ that stay bounded as $m$ grows, since such a sum takes the
value $\alpha_i(j)$ at $p_i^{\,j}$, where the sum lies within $(2\lceil\log_2n\rceil+1)\eps$ of $f$. Along a
diagonal choice of $m\to\infty$ the sums converge to a function $h$ as in the first statement.

The duality of Lemma~\ref{lem:duality} and the exchanges of Lemma~\ref{lem:halving} correspond to the two steps of the proof of an upper bound of Brudnyi and Kalton. They consider the continuous functions $\gamma$ on a closed bounded convex subset of $\R^n$ with $\abs{\gamma(a)+\gamma(a')-2\gamma\bigl(\frac{a+a'}2\bigr)}\le1$ for all points $a,a'$ of the subset. The supremum, over all such functions and all subsets, of the smallest distance from the function to an affine function lies between $\frac12\log_2(\lfloor n/2\rfloor+1)$ and $\frac12\lfloor\log_2n\rfloor+\frac54$ \cite[Theorem~3.1]{BK}, and the lower bound comes from a difference of two functions $\frac12\sum_jc_j\log_2c_j$ on a product of two simplices \cite[Lemma~3.5 and the proof of Theorem~3.1]{BK}.

Brudnyi and Kalton prove the upper bound in two steps, a duality with two probability measures of the same barycenter and a halving of the number of atoms of a measure \cite[Proposition~3.2, Corollary~3.3 and Lemma~3.4]{BK}.

Chierichetti, Das, Dasgupta and Kumar prove that every function $\nu$ of the subsets of an $n$-element set that satisfies the modular equation $\nu(T)+\nu(T')=\nu(T\cup T')+\nu(T\cap T')$ up to an error $\eps$ lies within a distance of order $\eps\log n$ of a solution of the equation \cite[Theorem~14]{CDDK}. Their proof uses a duality with two distributions of the same marginals \cite[Lemma~10]{CDDK} and layers of unions and intersections of independent samples.

For arithmetic functions the duality of Lemma~\ref{lem:duality} appears, as an inequality, in the proof of the criterion of Kochanek \cite[Theorem~1.7]{K09}, described after the proof of Lemma~\ref{lem:duality}. A one-prime case of the exchange of Lemma~\ref{lem:exchange} is a step of the proof of \cite[Theorem~1.8]{K09}, described after the proof of Lemma~\ref{lem:exchange}.

On the squarefree integers whose prime divisors lie among finitely many fixed primes the question has a positive answer. For every real function $\nu$ on the subsets of a finite set with $\nu(\emptyset)=0$ and $\abs{\nu(T\cup T')-\nu(T)-\nu(T')}\le\eps$ for all disjoint subsets $T,T'$, the theorem of Kalton and Roberts \cite[Theorem~4.1]{KR} gives an additive set function $\mu$ within $K\eps$ of $\nu$. For $f$ with \eqref{eq:almost} and distinct primes $p_1,\dots,p_n$ the function $\nu$ with $\nu(\emptyset)=0$ and $\nu(T)=f\bigl(\prod_{p\in T}p\bigr)$ for the nonempty sets $T\subseteq\{p_1,\dots,p_n\}$ satisfies this hypothesis. An additive function $h$ with $h(p_i)=\mu(\{p_i\})$ for $1\le i\le n$ therefore lies within $K\eps$ of $f$ at the squarefree integers greater than $1$ whose prime divisors lie among $p_1,\dots,p_n$, and $\abs{f(1)-h(1)}=\abs{f(1)}\le\eps$.

This argument is the proof of \cite[Theorem~1.5]{K09} for squarefree integers. That proof groups the prime powers in the factorizations of finitely many integers by their prime and applies \cite[Proposition~1.4]{K09} with these groups as the parts \cite[pp.~135--136]{K09}. For squarefree integers every part has one element, and the proposition is then the theorem of Kalton and Roberts.

Theorem~1.9 of the corrigendum \cite{K11}, applied to the function $x\mapsto f\bigl(\prod_{p\mid x}p\bigr)$, gives one additive function within $K^*\eps$ of $f$ on all squarefree integers. For coprime $x$ and $y$ the
integers $\prod_{p\mid x}p$ and $\prod_{p\mid y}p$ are coprime and their product is $\prod_{p\mid xy}p$, so the
function $x\mapsto f\bigl(\prod_{p\mid x}p\bigr)$ satisfies \eqref{eq:almost}. Two integers with the same prime
divisors have the same value under this function.

The growth of the best constant of Theorem~\ref{thm:n-primes} with $n$ therefore comes from the integers that are not squarefree.

The functions $\gamma$ of Brudnyi and Kalton show the same contrast between a bound independent of $n$ and the order $\log n$. The supremum, over these functions, of the smallest distance to an affine function is of order $\log n$ on the simplex with $n$ vertices \cite[Theorem~3.6]{BK} and is bounded independently of $n$ on the cube $[-1,1]^n$, by the theorem of Kalton and Roberts \cite[Theorem~3.9(c)]{BK}.

For the functions $\gamma$ that satisfy, up to a fixed error, the equation $\gamma(ta+{(1-t)}a')=\nobreak t\gamma(a)+{(1-t)}\gamma(a')$ of affine functions, Laczkovich shows the order $\log n$ on the simplex \cite{Lac}, as reported in \cite[Section~4]{CCP}, and Cabello S\'anchez, Castillo and Papini derive a bound independent of $n$ on the cube from a result of Kalton and Roberts \cite[Corollary~1]{CCP}.

For the set functions of Chierichetti, Das, Dasgupta and Kumar the theorem of Kalton and Roberts gives the order $\eps$, as Feige, Feldman and Talgam-Cohen observe \cite[Section~1.1]{FFT}.

Kochanek also considers the multiplicative case \cite{K08,K09}, to which Theorem~\ref{thm:mult} carries Theorem~\ref{thm:main}. A function
$\psi\colon\N\to\C\setminus\{0\}$ is \emph{multiplicative} if $\psi(xy)=\psi(x)\psi(y)$ for all
coprime $x,y\in\N$.

Kochanek's hypothesis (M) \cite[p.~131]{K09} on a function $g\colon\N\to\C\setminus\{0\}$ is the
inequality $\abs{g(xy)/(g(x)g(y))-1}\le\eps$ for all coprime $x,y\in\N$.

Theorem~3 of Kochanek's 2008 paper adds to (M) the hypothesis of Theorem~2 of that paper, and Theorem~4 adds
the hypothesis of Theorem~1, each with quotients in place of differences \cite[Theorems~3 and~4]{K08}.

Theorem~2.2 of \cite{K09} is stated under (M) alone. The theorem asserts that every $g$ with (M) for some $\eps\in[0,1)$ has a multiplicative function
$\psi\colon\N\to\C\setminus\{0\}$ with $\abs{g(x)/\psi(x)-1}\le\delta(\eps)$ and
$\abs{\psi(x)/g(x)-1}\le\delta(\eps)$ for all $x\in\N$, where $\delta(\eps)$ depends only on
$\eps$.

The corrigendum gives a corrected version
of Theorem~2.2 with the additional hypothesis that
${\abs{g(x)/g(y)-1}\le\min\{\sqrt3/2,\,2\eps-\eps^2,\,2\eps\sqrt{1-\eps^2}\}}$ for all $x,y\in\N$ with the
same prime divisors \cite[Theorem~2.1]{K11}.

\begin{theorem}\label{thm:mult}
Let $f$ be a function as in Theorem~\ref{thm:main}, let $0<\eps<1$ and $g=(1+\eps)^f$. Then
\[
\Bigl\lvert\frac{g(xy)}{g(x)g(y)}-1\Bigr\rvert\le\eps\qquad\text{for all coprime }x,y\in\N,
\]
and every multiplicative function $\psi\colon\N\to\C\setminus\{0\}$ satisfies
\[
\sup_{x\in\N}\max\Bigl(\Bigl\lvert\frac{g(x)}{\psi(x)}\Bigr\rvert,\,
\Bigl\lvert\frac{\psi(x)}{g(x)}\Bigr\rvert\Bigr)=\infty.
\]
\end{theorem}

Theorem~1.5 of \cite{K09} is the positive answer to the question with $L=K$, and
Theorem~\ref{thm:main} contradicts it. For the
function $f$ of the proof of Theorem~\ref{thm:main} the differences $f(x)-f(y)$ are unbounded on the
pairs of integers $x,y$ with the same prime divisors, so the second hypothesis of
\cite[Theorem~1.9]{K11} fails for $f$ and every $\eps\ge0$, as the end of Section~\ref{sec:mult} shows.

Theorem~\ref{thm:mult} contradicts
\cite[Theorem~2.2]{K09}, as Section~\ref{sec:mult} shows.

Proposition~1.4 of \cite{K09} takes a partition of a finite set and the family of the subsets that contain
at most one element of each part. The proposition states the theorem of Kalton and Roberts, with the same
constant $K$, for the functions on this family. For a set $B$ of $n=2^{45}$ primes, where $\log_2n=45>K$, a set
function built from $f_B$ contradicts this proposition, as Proposition~\ref{prop:set-function} shows.

\section{The entropy of the exponents on a set of primes}\label{sec:block}

For a prime $p$ and $x\in\N$ let $v_p(x)$ be the exponent of $p$ in the factorization of $x$.

For
$f\colon\N\to\R$ and coprime $x,y\in\N$ the \emph{defect} of $f$ at the pair $(x,y)$ is
\[
\Delta_f(x,y)=f(xy)-f(x)-f(y).
\]
The pair $x=y=1$ gives
$\Delta_f(1,1)=-f(1)$, so \eqref{eq:almost} implies $\abs{f(1)}\le\eps$.

\needspace{9\baselineskip}
The following description of the additive functions is classical.

\begin{lemma}\label{lem:additive}
Every additive function $h\colon\N\to\R$ satisfies $h(1)=0$ and
\begin{equation}\label{eq:additive-formula}
h(x)=\sum_{p\mid x}h\bigl(p^{v_p(x)}\bigr)\qquad(x\in\N).
\end{equation}
Conversely, for arbitrary real numbers $\alpha(p,j)$, indexed by the primes $p$ and the integers
$j\ge1$, the function $x\mapsto\sum_{p\mid x}\alpha\bigl(p,v_p(x)\bigr)$ is additive.
\end{lemma}

\begin{proof}
The pair $x=y=1$ gives $h(1)=2h(1)$, hence $h(1)=0$.

For $x>1$ choose a prime $p$ dividing $x$ and
put $x'=x/p^{v_p(x)}$. The integers $p^{v_p(x)}$ and $x'$ are coprime, so
$h(x)=h\bigl(p^{v_p(x)}\bigr)+h(x')$, and induction on the number of primes dividing $x$ gives
\eqref{eq:additive-formula}.

For the converse let $x$ and $y$ be coprime. A prime $p$ dividing $xy$ divides exactly one of $x$
and $y$, and $v_p(xy)$ equals $v_p(x)$ in the first case and $v_p(y)$ in the second. The sum for
$xy$ is therefore the sum for $x$ plus the sum for $y$.
\end{proof}

Fix an integer $n\ge1$ and a set $B$ of $n$ primes. For $x\in\N$ and $j\ge1$ let $N_j(x)$ be the
number of primes $p\in B$ with $v_p(x)=j$, and put
\[
c_j(x)=\frac{N_j(x)}{n},\qquad \omega_B(x)=\sum_{j\ge1}N_j(x).
\]

The number $\omega_B(x)$ counts the primes of $B$ that divide $x$, so
$\sum_{j\ge1}c_j(x)=\omega_B(x)/n\le1$.

Let $\eta(t)=-t\log_2t$ for $t>0$ and $\eta(0)=0$, and let $H(t)=\eta(t)+\eta(1-t)$ for
$0\le t\le1$ be the binary entropy. The function $H$ takes values in $[0,1]$ and vanishes at $0$
and at $1$.

Define
\begin{equation}\label{eq:FB}
F_B(x)=\sum_{j\ge1}\eta\bigl(c_j(x)\bigr),\qquad
f_B(x)=2F_B(x)-\mathbf 1_{\{\omega_B(x)\ge1\}},
\end{equation}
where the last term is $1$ if $\omega_B(x)\ge1$ and $0$ if $\omega_B(x)=0$. For $\omega_B(x)=0$
every $c_j(x)$ vanishes, so $F_B(x)=0$ and $f_B(x)=0$.

On the integers $x$ divisible by every prime of $B$, the number $F_B(x)$ is $1/{\ln2}$ times the value of Ribe's functional \cite{Ribe}, in the form of \cite[Example~9]{CS}, at the vector $c(x)=(c_j(x))_{j\ge1}$.

\enlargethispage{2\baselineskip}
\begin{lemma}\label{lem:loss}
Let $x,y\in\N$ be coprime and write $a_j=c_j(x)$ and $b_j=c_j(y)$ for $j\ge1$. Then
$c_j(xy)=a_j+b_j$ for every $j\ge1$, $\omega_B(xy)=\omega_B(x)+\omega_B(y)$, and
\begin{equation}\label{eq:loss}
F_B(x)+F_B(y)-F_B(xy)=\sum_{j\,:\,a_j+b_j>0}(a_j+b_j)\,H\Bigl(\frac{a_j}{a_j+b_j}\Bigr).
\end{equation}
The right-hand side of \eqref{eq:loss} lies between $0$ and $1$.
\end{lemma}

\begin{proof}
\emph{Step 1: the counts add.} Let $p\in B$. Since $x$ and $y$ are coprime, $v_p(x)=0$ or
$v_p(y)=0$, so $v_p(xy)$ is the larger of $v_p(x)$ and $v_p(y)$. For $j\ge1$ the equality
$v_p(xy)=j$ therefore holds exactly when one of $v_p(x)=j$ and $v_p(y)=j$ holds, and these two
equalities exclude each other.

Counting the primes of $B$ gives $N_j(xy)=N_j(x)+N_j(y)$, hence
$c_j(xy)=a_j+b_j$, and summing over $j$ gives $\omega_B(xy)=\omega_B(x)+\omega_B(y)$.

\emph{Step 2: an identity for $\eta$.} For real $a,b\ge0$ with $a+b>0$,
\begin{equation}\label{eq:eta}
\eta(a)+\eta(b)-\eta(a+b)=(a+b)\,H\Bigl(\frac{a}{a+b}\Bigr).
\end{equation}
The identity \eqref{eq:eta} is the grouping rule of the entropy. For $a,b>0$ both sides equal $a\log_2\frac{a+b}{a}+b\log_2\frac{a+b}{b}$. For $a=0$ the left side
is $\eta(b)-\eta(b)=0$ and the right side is $b\,H(0)=0$, and the case $b=0$ is symmetric.

\emph{Step 3: summation.} By Step~1 the numbers $c_j(x)$, $c_j(y)$ and $c_j(xy)$ are $a_j$, $b_j$
and $a_j+b_j$, and all three vanish for all but finitely many $j$. By \eqref{eq:FB},
\[
F_B(x)+F_B(y)-F_B(xy)=\sum_{j\ge1}\bigl(\eta(a_j)+\eta(b_j)-\eta(a_j+b_j)\bigr).
\]

A term with $a_j+b_j=0$ has $a_j=b_j=0$ and vanishes. By \eqref{eq:eta} every other term equals
${(a_j+b_j)}\,H\bigl(a_j/(a_j+b_j)\bigr)$, and the sum of these terms is the
right-hand side of \eqref{eq:loss}.

\emph{Step 4: the bounds.} Since $0\le H\le1$, each term of the right-hand side of \eqref{eq:loss}
lies between $0$ and $a_j+b_j$. The numbers $a_j+b_j=c_j(xy)$ have the sum $\omega_B(xy)/n$, so
\[
0\le\sum_{j\,:\,a_j+b_j>0}(a_j+b_j)\,H\Bigl(\frac{a_j}{a_j+b_j}\Bigr)
\le\sum_{j\ge1}(a_j+b_j)=\frac{\omega_B(xy)}{n}\le1.\qedhere
\]
\end{proof}

Ribe's inequality for the function $t\ln\,\abs t$ \cite{Ribe}, in the form of \cite[Lemma~8]{CS}, states that
$\bigl\lvert(a+b)\ln\,\abs{a+b}-a\ln\,\abs a-b\ln\,\abs b\bigr\rvert\le(\ln2)(\abs a+\abs b)$ for all real $a,b$, with
$0\ln0=0$. For $a,b\ge0$ with $a+b>0$ the expression inside the absolute value is $(\ln2)\bigl(\eta(a)+\eta(b)-\eta(a+b)\bigr)$,
which is nonnegative by \eqref{eq:eta}. For these $a,b$ Ribe's inequality is therefore the inequality
$\eta(a)+\eta(b)-\eta(a+b)\le a+b$, which the proof of Lemma~\ref{lem:loss} draws from \eqref{eq:eta}
and $H\le1$.

\begin{lemma}\label{lem:defect}
Let $x,y\in\N$ be coprime. If $\omega_B(x)\ge1$ and $\omega_B(y)\ge1$, then
\[
\Delta_{f_B}(x,y)=1-2\bigl(F_B(x)+F_B(y)-F_B(xy)\bigr),
\]
and in every other case $\Delta_{f_B}(x,y)=0$. Consequently $\abs{\Delta_{f_B}(x,y)}\le1$ for all
coprime $x,y$.
\end{lemma}

\begin{proof}
Let $\omega_B(x)\ge1$ and $\omega_B(y)\ge1$. Then $\omega_B(xy)\ge1$ by Lemma~\ref{lem:loss}, and
\eqref{eq:FB} gives
\begin{align*}
\Delta_{f_B}(x,y)&=\bigl(2F_B(xy)-1\bigr)-\bigl(2F_B(x)-1\bigr)-\bigl(2F_B(y)-1\bigr)\\
&=1-2\bigl(F_B(x)+F_B(y)-F_B(xy)\bigr).
\end{align*}
By Lemma~\ref{lem:loss} the number $F_B(x)+F_B(y)-F_B(xy)$ lies in $[0,1]$, so
$\Delta_{f_B}(x,y)$ lies in $[-1,1]$.

Let $\omega_B(y)=0$. Then $c_j(xy)=c_j(x)$ for every $j\ge1$ by Lemma~\ref{lem:loss}, so
$F_B(xy)=F_B(x)$, $\omega_B(xy)=\omega_B(x)$ and $f_B(xy)=f_B(x)$. Since $f_B(y)=0$, the defect
$\Delta_{f_B}(x,y)$ vanishes. The case $\omega_B(x)=0$ is symmetric.
\end{proof}

\enlargethispage{2\baselineskip}
\needspace{8\baselineskip}
\begin{lemma}\label{lem:normalized}
For a prime $p$ and an integer $j\ge1$,
\[
f_B(p^j)=\frac2n\log_2n-1\quad\text{if }p\in B,\qquad f_B(p^j)=0\quad\text{if }p\notin B.
\]
The function
\begin{equation}\label{eq:phiB}
f_B^*=f_B-\Bigl(\frac2n\log_2n-1\Bigr)\,\omega_B
\end{equation}
has the same defect as $f_B$ and vanishes at $1$, at every prime power and at every $x$ with
$\omega_B(x)=0$.
\end{lemma}

\begin{proof}
At $x=p^j$ with $p\in B$ the only nonzero entry of the vector $c(x)$ is $c_j(x)=1/n$, so $F_B(p^j)=\frac1n\log_2n$ and
$f_B(p^j)=\frac2n\log_2n-1$. At $x=p^j$ with $p\notin B$ the number $\omega_B(x)$ is $0$, so $f_B(p^j)=0$ by
\eqref{eq:FB}.

The function $\omega_B$ is additive by Lemma~\ref{lem:loss}, so $\Delta_{\omega_B}(x,y)=0$ for
all coprime $x,y$. The defect $\Delta_f(x,y)$ is linear in $f$, so \eqref{eq:phiB} gives
\[
\Delta_{f_B^*}(x,y)=\Delta_{f_B}(x,y)-\Bigl(\frac2n\log_2n-1\Bigr)\Delta_{\omega_B}(x,y)
=\Delta_{f_B}(x,y).
\]

The value $\omega_B(p^j)$ is $1$ for $p\in B$ and $0$ for
$p\notin B$, and $\omega_B(x)=0$ implies $f_B(x)=0$, so $f_B^*$ vanishes at every prime power
and at every $x$ with $\omega_B(x)=0$, in particular at $x=1$.
\end{proof}

The function $f_B^*$ is $f_B$ minus the additive function that agrees with $f_B$ on the prime powers,
and the proof of \cite[Theorem~2]{K08} begins with this subtraction.

\section{The lower bound on \texorpdfstring{$n$}{n} primes and the function at infinite distance}\label{sec:lower}

\begin{proposition}\label{prop:lower}
Let $B=\{p_1,\dots,p_n\}$ be a set of $n$ primes. For $1\le j\le n$ and ${0\le s\le n-1}$~put
\[
u_j=\prod_{i=1}^np_i^{\,j},\qquad z_s=\prod_{i=1}^np_i^{\,j_s(i)},\qquad
j_s(i)=1+\bigl((i+s)\bmod n\bigr).
\]
For every additive function $h\colon\N\to\R$ one of the $2n$ integers
$x\in\{u_1,\dots,u_n,z_0,\dots,z_{n-1}\}$ satisfies $\abs{f_B(x)-h(x)}\ge\log_2n$.
\end{proposition}

\begin{proof}
\emph{Step 1: the values of $f_B$.} Every prime of $B$ has exponent $j$ in $u_j$, so
$c_j(u_j)=1$, all other entries of the vector $c(u_j)$ vanish, and $F_B(u_j)=\eta(1)=0$. For fixed
$s$ the map $i\mapsto j_s(i)$ is a bijection of $\{1,\dots,n\}$ onto itself, so $c_j(z_s)=1/n$ for
$1\le j\le n$ and $F_B(z_s)=n\,\eta(1/n)=\log_2n$.

Every prime of $B$ divides each of the $2n$
integers, so \eqref{eq:FB} gives
\[
f_B(u_j)=-1\quad(1\le j\le n),\qquad f_B(z_s)=2\log_2n-1\quad(0\le s\le n-1).
\]

\emph{Step 2: an additive function has the same sum over the integers $u_j$ as over the integers $z_s$.} Let $h$ be additive.
Formula \eqref{eq:additive-formula} gives
\[
\sum_{j=1}^nh(u_j)=\sum_{i=1}^n\sum_{j=1}^nh\bigl(p_i^{\,j}\bigr),\qquad
\sum_{s=0}^{n-1}h(z_s)=\sum_{i=1}^n\sum_{s=0}^{n-1}h\bigl(p_i^{\,j_s(i)}\bigr).
\]
For fixed $i$ the map $s\mapsto j_s(i)$ is a bijection of $\{0,\dots,n-1\}$ onto $\{1,\dots,n\}$,
so the two double sums agree.

\emph{Step 3: conclusion.} Let $D$ be the largest of the $2n$ numbers $\abs{f_B(x)-h(x)}$.

By
Step~1 the sum of $f_B$ over the integers $z_s$ is $n(2\log_2n-1)$ and the sum over the integers
$u_j$ is $-n$. Hence
\begin{align*}
2n\log_2n&\byw{Step 1}{=}\sum_{s=0}^{n-1}f_B(z_s)-\sum_{j=1}^nf_B(u_j)\\
&\byw{Step 2}{=}\sum_{s=0}^{n-1}(f_B-h)(z_s)-\sum_{j=1}^n(f_B-h)(u_j)\\
&\byw{}{\le}2nD,
\end{align*}
because each of the $2n$ terms of the second line is at most $D$ in absolute value. Therefore
$D\ge\log_2n$.
\end{proof}

The vector $c(u_j)$ is the $j$th unit vector of $\ell_1$, and each vector $c(z_s)$ is the average of the
first $n$ unit vectors. The comparison of the unit vectors with their
average is made in the proof of \cite[Theorem~4.6]{Kal}, in the proof of \cite[Theorem~3.1]{BK} and
in \cite[Example~9(b)]{CS}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $B_1,B_2,\dots$ be pairwise disjoint sets of primes with $\abs{B_k}=n_k=2^{4^k}$, and put
\[
f=\sum_{k\ge1}2^{-k}f_{B_k}^*.
\]

\emph{Step 1: the sum is finite at every integer, and $f$ vanishes at $1$ and at every prime
power.} An integer $x$ has finitely many prime divisors and the sets $B_k$ are pairwise disjoint,
so $\omega_{B_k}(x)=0$ for all but finitely many $k$. By Lemma~\ref{lem:normalized} the term
$f_{B_k}^*(x)$ vanishes for these $k$, and every term vanishes at $1$ and at every prime
power.

\emph{Step 2: the defect of $f$.} Let $x,y$ be coprime. By Step~1, applied to the three integers $xy$, $x$ and
$y$, the numbers $f_{B_k}^*(xy)$, $f_{B_k}^*(x)$ and $f_{B_k}^*(y)$ vanish for all but finitely
many $k$. The sum
\[
\Delta_f(x,y)=\sum_{k\ge1}2^{-k}\Delta_{f_{B_k}^*}(x,y)
\]
therefore has finitely many nonzero terms, with indices at most some integer $k_0$.

The $k$th term
has absolute value at most $2^{-k}$ by Lemmas~\ref{lem:defect} and~\ref{lem:normalized}, so
\[
\abs{\Delta_f(x,y)}\le\sum_{k\le k_0}2^{-k}=1-2^{-k_0}<1.
\]

\emph{Step 3: the distance.} Fix $k\ge1$ and an additive function $h$, and let $u_j$ and $z_s$ be
the $2n_k$ integers of Proposition~\ref{prop:lower} for the set $B_k$. Every prime dividing one of
these integers lies in $B_k$ and in no set $B_{k'}$ with $k'\ne k$. For such $k'$ the function
$\omega_{B_{k'}}$ vanishes at the $2n_k$ integers, so $f_{B_{k'}}^*$ vanishes at them by
Lemma~\ref{lem:normalized}. Hence $f=2^{-k}f_{B_k}^*$ at each of the $2n_k$ integers.

The function $h'=2^kh+\bigl(\frac2{n_k}\log_2n_k-1\bigr)\,\omega_{B_k}$ is additive, because $h$
is additive and $\omega_{B_k}$ is additive by Lemma~\ref{lem:loss}.

By \eqref{eq:phiB} for the set
$B_k$ the function $f_{B_k}-\bigl(\frac2{n_k}\log_2n_k-1\bigr)\,\omega_{B_k}$ is $f_{B_k}^*$, and
$f_{B_k}^*=2^kf$ at the $2n_k$ integers. At these integers therefore
\[
f_{B_k}-h'=f_{B_k}^*-2^kh=2^k(f-h).
\]

By Proposition~\ref{prop:lower} for the set $B_k$ and the additive function $h'$, one of the $2n_k$
integers, $x$, satisfies
\[
\abs{f_{B_k}(x)-h'(x)}\ge\log_2n_k=4^k,\qquad\text{hence}\qquad
\abs{f(x)-h(x)}\ge2^{-k}\cdot4^k=2^k.
\]
Since $k$ is arbitrary, $\sup_{x\in\N}\,\abs{f(x)-h(x)}=\infty$.
\end{proof}

\section{The upper bound on \texorpdfstring{$n$}{n} primes}\label{sec:upper}

Let $n\ge1$, let $p_1,\dots,p_n$ be distinct primes and let $S$ be the set of the integers
$\prod_{i=1}^np_i^{e_i}$ with integers $e_i\ge0$.

The integer $1$ lies in $S$, and for $x\in S$ and a prime $p$ dividing $x$ the integers $p^{v_p(x)}$
and $x/p^{v_p(x)}$ lie in $S$. The proof of Lemma~\ref{lem:additive} therefore
applies to $S$. The functions additive on $S$ are the functions
\begin{equation}\label{eq:additive-S}
\prod_{i=1}^np_i^{e_i}\;\longmapsto\;\sum_{i\,:\,e_i\ge1}\alpha_i(e_i)
\end{equation}
with arbitrary real numbers $\alpha_i(j)$, $1\le i\le n$, $j\ge1$, and the function
\eqref{eq:additive-S} takes the value $\alpha_i(j)$ at $p_i^{\,j}$.

Fix an integer $m\ge1$ and a function $f\colon S\to\R$ with the hypothesis of the first statement of
Theorem~\ref{thm:n-primes} for $\eps=1$, that is, $\abs{f(xy)-f(x)-f(y)}\le1$ for all coprime $x,y\in S$.

Let $\Omega=\{0,\dots,m\}^n$, let $\pi(e)=\prod_{i=1}^np_i^{e_i}$ for
$e=(e_1,\dots,e_n)\in\Omega$, and put $G=f\circ\pi$.

For $e,e'\in\Omega$ and a set
$A\subseteq\{1,\dots,n\}$ with complement $A^c$ we write $e_Ae'_{A^c}$ for the vector with entries
$e_i$ for $i\in A$ and $e'_i$ for $i\notin A$. The zero vector of $\Omega$ is written $0$, so that
$e_A0_{A^c}$ has the entries $e_i$ for $i\in A$ and zeros elsewhere.

\begin{lemma}\label{lem:exchange}
For all $e,e'\in\Omega$ and all $A\subseteq\{1,\dots,n\}$,
\[
\bigl\lvert G(e)+G(e')-G(e'_Ae_{A^c})-G(e_Ae'_{A^c})\bigr\rvert\le4.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the defect between the two parts of a vector.} For $e\in\Omega$ the integers
$\pi(e_A0_{A^c})$ and $\pi(0_Ae_{A^c})$ are coprime and their product is $\pi(e)$. The number
\[
\rho(e)=G(e)-G(e_A0_{A^c})-G(0_Ae_{A^c})
\]
is therefore of the form $f(xy)-f(x)-f(y)$ with coprime $x,y\in S$, and $\abs{\rho(e)}\le1$.

\emph{Step 2: the four vectors.} The definition of $\rho$ at the four vectors $e$, $e'$,
$e'_Ae_{A^c}$ and $e_Ae'_{A^c}$ reads
\begin{align*}
G(e)&=\rho(e)+G(e_A0_{A^c})+G(0_Ae_{A^c}),\\
G(e')&=\rho(e')+G(e'_A0_{A^c})+G(0_Ae'_{A^c}),\\
G(e'_Ae_{A^c})&=\rho(e'_Ae_{A^c})+G(e'_A0_{A^c})+G(0_Ae_{A^c}),\\
G(e_Ae'_{A^c})&=\rho(e_Ae'_{A^c})+G(e_A0_{A^c})+G(0_Ae'_{A^c}).
\end{align*}
In the sum of the first two lines minus the last two lines each of the numbers $G(e_A0_{A^c})$,
$G(0_Ae_{A^c})$, $G(e'_A0_{A^c})$ and $G(0_Ae'_{A^c})$ occurs once with each sign, so
\[
G(e)+G(e')-G(e'_Ae_{A^c})-G(e_Ae'_{A^c})
=\rho(e)+\rho(e')-\rho(e'_Ae_{A^c})-\rho(e_Ae'_{A^c}).
\]
The right-hand side is a sum of four numbers of absolute value at most $1$.
\end{proof}

When $A$ has one element $i$, with $e_i\ge1$ and $e'_i=0$, the expression bounded in Lemma~\ref{lem:exchange} is the one that Kochanek bounds, by the same splitting of an integer into two coprime factors, in the induction step of the proof of \cite[Theorem~1.8]{K09}, as corrected in \cite[p.~91]{K11}.

For a probability distribution $P$ on $\Omega$ and a function $\xi\colon\Omega\to\R$ we write
$\E_P\xi$ for the mean $\sum_{e\in\Omega}P(e)\xi(e)$.

For a set
$C\subseteq\{1,\dots,n\}$ let $P_C$ be the distribution of $(e_i)_{i\in C}$ when $e$ has
distribution $P$, and let $P_i=P_{\{i\}}$, so that $P_i(j)$ is the probability under $P$ that $e_i=j$.

The product distribution
$\overline P=P_1\otimes\dots\otimes P_n$ on $\Omega$ has the same $n$ marginals $P_1,\dots,P_n$ as
$P$.

\begin{lemma}\label{lem:halving}
Every probability distribution $P$ on $\Omega$ satisfies
$\abs{\E_PG-\E_{\overline P}G}\le2\lceil\log_2n\rceil$.
\end{lemma}

\begin{proof}
\emph{Step 1: a chain of distributions from $P$ to $\overline P$.} Let $r=\lceil\log_2n\rceil$.
Since $2^r\ge n$, there are distinct labels $\lambda(1),\dots,\lambda(n)\in\{0,1\}^r$.

For
$0\le\ell\le r$ let $\mathcal C_\ell$ be the partition of $\{1,\dots,n\}$ into the classes of
indices whose labels have the same first $\ell$ digits, and put
\[
P^{(\ell)}=\bigotimes_{C\in\mathcal C_\ell}P_C,
\]
the distribution on $\Omega$ under which the vectors $(e_i)_{i\in C}$, $C\in\mathcal C_\ell$, are
independent with distributions $P_C$.

The partition $\mathcal C_0$ has the single class $\{1,\dots,n\}$ and every class of
$\mathcal C_r$ is a singleton, so $P^{(0)}=P$ and $P^{(r)}=\overline P$.

\emph{Step 2: one exchange leads from $P^{(\ell)}$ to $P^{(\ell+1)}$.} Fix $\ell<r$ and let $A$ be
the set of indices $i$ whose label has digit $\ell+1$ equal to $1$.

Let $X$ and $X'$ be independent
random vectors with distribution $P^{(\ell)}$, and put $Y=X'_AX_{A^c}$ and $Y'=X_AX'_{A^c}$.

The
nonempty sets among $C\setminus A$ and $C\cap A$, for $C\in\mathcal C_\ell$, are the classes of
$\mathcal C_{\ell+1}$.

The $2\abs{\mathcal C_\ell}$ random vectors $X_C=(X_i)_{i\in C}$ and $X'_C=(X'_i)_{i\in C}$,
$C\in\mathcal C_\ell$, are independent, and $X_C$ and $X'_C$ have distribution $P_C$, because $X$ and $X'$ are independent with the product distribution $P^{(\ell)}$. The restriction of $Y$ to $C\setminus A$ is the
restriction of $X_C$, with distribution $P_{C\setminus A}$, and the restriction of $Y$ to
$C\cap A$ is the restriction of $X'_C$, with distribution $P_{C\cap A}$. 

The entries of $Y$ on two different classes of $\mathcal C_{\ell+1}$ come from two different
vectors among the $2\abs{\mathcal C_\ell}$ independent vectors $X_C$ and $X'_C$. The restrictions of $Y$ to
the classes of $\mathcal C_{\ell+1}$ are therefore independent with distributions $P_{C'}$,
$C'\in\mathcal C_{\ell+1}$, so $Y$ has distribution $P^{(\ell+1)}$. By the symmetry between $X$ and
$X'$, so has $Y'$.

\emph{Step 3: the cost of one exchange.} Lemma~\ref{lem:exchange} with $e=X$ and $e'=X'$ gives
\[
\bigl\lvert G(X)+G(X')-G(Y)-G(Y')\bigr\rvert\le4
\]
at every outcome. The vectors $X$ and $X'$ have distribution
$P^{(\ell)}$, and by Step~2 the vectors $Y$ and $Y'$ have distribution $P^{(\ell+1)}$, so the mean
of the expression inside the absolute value is $2\,\E_{P^{(\ell)}}G-2\,\E_{P^{(\ell+1)}}G$. This mean
has absolute value at most $4$, hence
\[
\bigl\lvert\E_{P^{(\ell)}}G-\E_{P^{(\ell+1)}}G\bigr\rvert\le2\qquad(0\le\ell\le r-1).
\]

\emph{Step 4: the sum over the chain.} By Step~1 the chain begins with $P^{(0)}=P$ and ends with
$P^{(r)}=\overline P$, so $\E_PG-\E_{\overline P}G$ is the sum of the $r$ differences
$\E_{P^{(\ell)}}G-\E_{P^{(\ell+1)}}G$, $0\le\ell\le r-1$. Hence
\[
\bigl\lvert\E_PG-\E_{\overline P}G\bigr\rvert
\le\sum_{\ell=0}^{r-1}\bigl\lvert\E_{P^{(\ell)}}G-\E_{P^{(\ell+1)}}G\bigr\rvert\by{Step 3}{\le}2r.\qedhere
\]
\end{proof}

The map $(X,X')\mapsto(Y,Y')$ of Step~2 is the recombination at $A$ of \cite[Section~1]{CaS}. Caputo and Sinclair state there that $Y$ has the distribution $P_A\otimes P_{A^c}$ when $X$ and $X'$ are independent with distribution $P$, and they call classical the result that repeated recombinations at sets $A$ drawn at random converge to the product of the marginals, under the condition that every two indices are separated by the random set with positive probability \cite[Sections~1 and~3.2]{CaS}.

For sets $A$ drawn uniformly from all subsets of $\{1,\dots,n\}$, Rabani, Rabinovich and Sinclair prove that the distribution reached after a number of steps of order $\log n$ is close in total variation to the product of the marginals \cite{RRS}, as reported in \cite[Section~1]{CaS}.

In the proof of Lemma~\ref{lem:halving} the sets $A$ are $\lceil\log_2n\rceil$ fixed sets, and the last recombination reaches the product of the marginals.

The halving of the number of atoms of a measure in \cite[Lemma~3.4]{BK} and the layers of unions and intersections of independent samples in the proof of \cite[Theorem~14]{CDDK} are earlier arguments with a number of steps of order $\log n$, each at a bounded cost.

By \eqref{eq:additive-S}, the functions additive on $S$, read on $\Omega$ through $\pi$, are the
functions of the space $W$ of the next lemma.

\begin{lemma}\label{lem:duality}
Let $W$ be the space of all functions $e\mapsto\sum_{i\,:\,e_i\ge1}\alpha_i(e_i)$ on $\Omega$, with
real numbers $\alpha_i(j)$ for $1\le i\le n$ and $1\le j\le m$, and let
$d=\min_{w\in W}\max_{e\in\Omega}\,\abs{G(e)-w(e)}$. If $d>0$, there are numbers
$\tau_+\ge\tau_-\ge0$ with $\tau_++\tau_-\le1$ and probability distributions $P$ and $Q$ on $\Omega$
such that
\[
d=\abs{\tau_+\E_PG-\tau_-\E_QG}
\qquad\text{and}\qquad
\tau_+P_i(j)=\tau_-Q_i(j)\quad\text{for }1\le i\le n\text{ and }1\le j\le m.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: a functional that vanishes on $W$.} Let $V$ be the space of all real functions on
$\Omega$ with the norm $\lVert\xi\rVert=\max_{e}\,\abs{\xi(e)}$. The subspace $W$ has finite
dimension, so the minimum $d=\min_{w\in W}\lVert G-w\rVert$ is attained. Let $d>0$.

By the Hahn--Banach theorem there is a linear functional $\phi$ on $V$ with $\phi(w)=0$ for
$w\in W$, with $\phi(G)=d$, and with $\abs{\phi(\xi)}\le\lVert\xi\rVert$ for all $\xi\in V$.

\emph{Step 2: the numbers $\abs{\beta(e)}$ have sum at most $1$.} Write
$\phi(\xi)=\sum_{e}\beta(e)\xi(e)$ with real numbers $\beta(e)$. The function $\sigma$ with
$\sigma(e)=1$ when $\beta(e)\ge0$ and $\sigma(e)=-1$ when $\beta(e)<0$ has norm $1$, so
$\sum_e\,\abs{\beta(e)}=\phi(\sigma)\le1$.

\emph{Step 3: the weights $\tau_+$, $\tau_-$ and the distributions $P$, $Q$.} Let $\beta^+(e)=\max(\beta(e),0)$ and
$\beta^-(e)=\max(-\beta(e),0)$, so that $\beta=\beta^+-\beta^-$ and
$\sum_e\beta^+(e)+\sum_e\beta^-(e)=\sum_e\,\abs{\beta(e)}\le1$.

Let $\tau_+$ be the larger and $\tau_-$
the smaller of the two numbers $\sum_e\beta^+(e)$ and $\sum_e\beta^-(e)$. Since $\phi(G)=d>0$, the
function $\beta$ is not zero, so $\tau_+>0$.

Let $P$ be the one of $\beta^+$ and $\beta^-$ with total weight $\tau_+$, divided by $\tau_+$, and let $Q$
be the other one divided by $\tau_-$, or any probability distribution on $\Omega$ when $\tau_-=0$. When the two
weights are equal, either of $\beta^+$ and $\beta^-$ can be taken for $P$. Then $P$ and $Q$ are
probability distributions on $\Omega$, and with one sign for all $\xi\in V$,
\[
\phi(\xi)=\sum_e\beta^+(e)\xi(e)-\sum_e\beta^-(e)\xi(e)=\pm\bigl(\tau_+\E_P\xi-\tau_-\E_Q\xi\bigr),
\]
with the sign $+$ when $P$ is $\beta^+$ divided by $\tau_+$.
At $\xi=G$ this gives
\[
d=\phi(G)=\abs{\tau_+\E_PG-\tau_-\E_QG}.
\]

\emph{Step 4: the condition on the marginals.} For each index $i$ and each
$j\in\{1,\dots,m\}$ the indicator function $\xi$ of the set $\{e\in\Omega:e_i=j\}$ is the function of $W$
with $\alpha_i(j)=1$ and all other numbers $\alpha_{i'}(j')$ equal to $0$. The means of $\xi$ are
$\E_P\xi=P_i(j)$ and $\E_Q\xi=Q_i(j)$. Since $\phi(\xi)=0$, Step~3 gives
$\tau_+P_i(j)=\tau_-Q_i(j)$.
\end{proof}

The duality in the proof of Lemma~\ref{lem:duality} is similar to the one of \cite[Proposition~3.2]{BK}, with the marginals of a distribution in place of the barycenter of a measure, and to the one of \cite[Lemma~10]{CDDK} for functions of sets. In these two dualities the approximating functions include the constants, and the two distributions carry equal weights.

The criterion of Kochanek for arithmetic functions \cite[Theorem~1.7]{K09} has two finite families of positive integers, whose sizes may differ, in place of the two distributions. The condition of Lemma~\ref{lem:duality} on the marginals becomes the condition that for every prime $p$ and every $j\ge1$ the two families contain equally many integers $x$ with $v_p(x)=j$.

In the proof of the criterion, Kochanek obtains from the Farkas lemma, for every finite set of prime powers, the duality of Lemma~\ref{lem:duality} as an inequality, with real weights on the integers and this condition on the weights \cite[pp.~131 and 137--138]{K09}. Lemma~\ref{lem:duality} states the equality for $d$, which the finite-dimensional Hahn--Banach theorem gives.

For $m=1$ the vectors of $\Omega$ are the indicator vectors of the subsets of $\{1,\dots,n\}$. For this case Ho and Kania prove a duality of the form of Lemma~\ref{lem:duality} for functions of sets, by the same Hahn--Banach argument; the masses of the positive and the negative part of their functional take the place of $\tau_+$ and $\tau_-$ \cite[Lemma~2.2 and formula~(2)]{HK}.

For a random vector $X$ with values in $\Omega$ and a random set $J\subseteq\{1,\dots,n\}$ we write
$X_J0_{J^c}$ for the random vector with the entries $X_i$ for $i\in J$ and $0$ for $i\notin J$, and $\E$
for the mean of a random variable with finitely many values.

\begin{lemma}\label{lem:thinning}
Let $G=f\circ\pi$ for the function $f$ fixed before Lemma~\ref{lem:exchange}, which satisfies
$\abs{f(xy)-f(x)-f(y)}\le1$ for all coprime $x,y\in S$. Let $Q$ be a probability distribution on $\Omega$ and let
$0\le\theta\le1$. Let $X$ be a random vector
with distribution $Q$, and let $J$ be a random subset of $\{1,\dots,n\}$, independent of $X$, that
contains each index independently with probability $\theta$. Then
\[
\bigl\lvert\E G(X_J0_{J^c})-\theta\,\E_QG\bigr\rvert\le1+\theta.
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the mean as a polynomial in $\theta$.} Let $U_1,\dots,U_n$ be independent random variables, uniform
on $[0,1]$ and independent of $X$, and for $0\le\theta\le1$ let $J(\theta)$ be the set of the indices
$i$ with $U_i\le\theta$.

The set $J(\theta)$ contains each index independently with probability $\theta$,
so the pair $(X,J(\theta))$ has the same distribution as the pair $(X,J)$ of the lemma.

Let $\kappa$ be the function on $[0,1]$ given by
\[
\kappa(\theta)=\E G(X_{J(\theta)}0_{J(\theta)^c})
=\sum_{A\subseteq\{1,\dots,n\}}\theta^{\abs A}(1-\theta)^{n-\abs A}\,\E G(X_A0_{A^c}).
\]
Here $0^0=1$, and the sum is the mean over the values $A$ of $J(\theta)$, since $J(\theta)$ is independent of $X$ and
equals $A$ with probability $\theta^{\abs A}(1-\theta)^{n-\abs A}$.

The function $\kappa$ is a polynomial, $\kappa(\theta)$ is the mean $\E G(X_J0_{J^c})$ of the lemma, and
$\kappa(1)=\E_QG$ because $J(1)=\{1,\dots,n\}$.

The polynomial $\kappa$ is the multilinear extension of the function $A\mapsto\E G(X_A0_{A^c})$ on the subsets
of $\{1,\dots,n\}$, taken at the point $(\theta,\dots,\theta)$. Chierichetti, Das, Dasgupta and Kumar name
multilinear extensions, followed by the stability of nearly linear functions, as a possible route for nearly
modular functions of sets \cite[Section~I]{CDDK}.

\emph{Step 2: $\kappa$ is additive up to an error $1$.} Let $\theta,\theta'\ge0$ with $\theta+\theta'\le1$, and
let $J'$ be the set of the indices $i$ with $\theta<U_i\le\theta+\theta'$. The sets $J(\theta)$ and $J'$ are
disjoint, and their union is $J(\theta+\theta')$.

The set $J'$ contains each index independently with
probability $\theta'$, independently of $X$, so $(X,J')$ has the same distribution as $(X,J(\theta'))$ and
$\E G(X_{J'}0_{J'^c})=\kappa(\theta')$.

At every outcome the integers $\pi(X_{J(\theta)}0_{J(\theta)^c})$ and $\pi(X_{J'}0_{J'^c})$ are coprime,
because the two sets of indices are disjoint, and the product of the two integers is $\pi(X_{J(\theta+\theta')}0_{J(\theta+\theta')^c})$.
The hypothesis on $f$ therefore bounds the difference
\[
G(X_{J(\theta+\theta')}0_{J(\theta+\theta')^c})-G(X_{J(\theta)}0_{J(\theta)^c})-G(X_{J'}0_{J'^c})
\]
by $1$ in absolute value at every outcome. The mean of this difference is
$\kappa(\theta+\theta')-\kappa(\theta)-\kappa(\theta')$,~so
\[
\abs{\kappa(\theta+\theta')-\kappa(\theta)-\kappa(\theta')}\le1\qquad(\theta,\theta'\ge0,\ \theta+\theta'\le1).
\]

\emph{Step 3: the function $\chi$.} Put
\[
\chi(\theta)=\kappa(\theta)-\theta\kappa(1)\qquad(0\le\theta\le1).
\]
Then $\chi(1)=0$,
and $\chi$ satisfies the inequality of Step~2, since the linear term cancels in
$\chi(\theta+\theta')-\chi(\theta)-\chi(\theta')$.

By Step~1, $\chi(\theta)=\E G(X_J0_{J^c})-\theta\,\E_QG$, so
the inequality of the lemma reads
\[
\abs{\chi(\theta)}\le1+\theta.
\]
A lemma of Skof on functions on an interval with the inequality of Step~2 \cite{Sk83}, as stated in
\cite[formula~(25)]{Sk13}, gives the bound $3+3\theta$.

\emph{Step 4: the multiples of $\theta$ modulo $1$.} Let $0<\theta<1$ be rational, and let $N$ be a positive integer such
that $N\theta$ is an integer.

Let $\langle\cdot\rangle$ be the function on $\R$ that has period $1$ and is the
identity on $(0,1]$.

The chain is the list of the $N$ points $\langle\theta\rangle,\langle2\theta\rangle,\dots,
\langle N\theta\rangle$ of $(0,1]$. Its first point is $\theta$, and its last point is $1$ because $N\theta$ is an integer.

Let $\zeta$ be the point of the chain at a position other than the last, and let $\zeta'$ be the point at the next
position.

The point $\zeta$ differs by an integer from the multiple of $\theta$ at the same position of the list
$\theta,2\theta,\dots,N\theta$, and $\langle\cdot\rangle$ has period $1$, so
$\zeta'=\langle\zeta+\theta\rangle$. Since $0<\zeta+\theta<2$,
\[
\zeta'=\begin{cases}\zeta+\theta&\text{if }\zeta+\theta\le1,\\ \zeta+\theta-1&\text{if }\zeta+\theta>1.\end{cases}
\]

In the first case the inequality of Step~2, which $\chi$ satisfies by Step~3, at the pair $(\zeta,\theta)$ gives
\[
\chi(\zeta')\ge\chi(\zeta)+\chi(\theta)-1.
\]

In the second case $\zeta=\zeta'+(1-\theta)$. The inequality at the pair $(\zeta',1-\theta)$ gives
$\chi(\zeta)\le\chi(\zeta')+\chi(1-\theta)+1$, and at the pair $(\theta,1-\theta)$, with $\chi(1)=0$, it
gives $\chi(1-\theta)\le1-\chi(\theta)$. Putting the second inequality into the first gives
\[
\chi(\zeta')\ge\chi(\zeta)-\chi(1-\theta)-1\ge\chi(\zeta)+\chi(\theta)-2.
\]

\emph{Step 5: $\chi(\theta)\le1+\theta$ for rational $\theta$.} A move from a point $\zeta$ of the chain to the
next point $\zeta'$ adds $\theta$ in the first case of Step~4 and $\theta-1$ in the second. The $N-1$ moves lead
from $\theta$ to $1$ and add $1-\theta$ in all, so $(N-1)\theta$ minus the number of moves in the second case is
$1-\theta$. The number of moves in the second case is therefore $N\theta-1$.

The differences $\chi(\zeta')-\chi(\zeta)$ over the $N-1$ moves add up to $\chi(1)-\chi(\theta)$, since the chain
begins at $\theta$ and ends at $1$. By Step~4 the difference is at least $\chi(\theta)-1$ at each of the $N-N\theta$
moves in the first case and at least $\chi(\theta)-2$ at each of the $N\theta-1$ moves in the second case. With $\chi(1)=0$ this gives
\[
-\chi(\theta)=\chi(1)-\chi(\theta)\ge(N-1)\bigl(\chi(\theta)-1\bigr)-(N\theta-1),
\]
that is, $N\chi(\theta)\le N+N\theta-2$. Hence $\chi(\theta)\le1+\theta-2/N\le1+\theta$.

\emph{Step 6: every $\theta$, and both signs.} The polynomial $\chi$ is continuous and the rational numbers
of $(0,1)$ are dense in $[0,1]$, so $\chi(\theta)\le1+\theta$ for $0\le\theta\le1$.

Steps~1 to~5
use only the inequality $\abs{f(xy)-f(x)-f(y)}\le1$ for coprime $x,y\in S$, which $-f$ satisfies as
well. For $-f$ the functions $G$, $\kappa$ and $\chi$ change sign, so $-\chi(\theta)\le1+\theta$. Hence
$\abs{\chi(\theta)}\le1+\theta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:n-primes}, first statement]
For $\eps=0$ the function $f$ is additive on $S$ and $h=f$.

For $\eps>0$ the function $f/\eps$
satisfies the hypothesis with $1$ in place of $\eps$, and a function $h$ additive on $S$ with
$\abs{f/\eps-h}\le2\lceil\log_2n\rceil+1$ on $S$ gives the function $\eps h$ for $f$. We therefore
let $\eps=1$, so that $f$ is as fixed before Lemma~\ref{lem:exchange}, and put $r=\lceil\log_2n\rceil$.

Let $d$ be the number of Lemma~\ref{lem:duality}, and for $d>0$ let $\tau_+$, $\tau_-$, $P$ and $Q$ be as in that lemma.

\emph{Step 1: the case $\tau_-=0$.} Let $d>0$ and $\tau_-=0$. Then $d=\tau_+\abs{\E_PG}$ and $d>0$ give $\tau_+>0$, and the
lemma gives $P_i(j)=0$ for every index $i$ and $1\le j\le m$, so $P$ is the point mass at the zero vector. Since $G(0)=f(1)$, $\abs{f(1)}\le1$ by the pair $x=y=1$, and
$\tau_+\le\tau_++\tau_-\le1$ by the lemma,
\[
d=\tau_+\abs{G(0)}=\tau_+\abs{f(1)}\le\tau_+\le1.
\]
For functions of sets, Ho and
Kania show by the same argument that both signs occur in their functional, since otherwise the conditions on the
marginals would put all its mass on the empty set, where these functions have the value~$0$ \cite[p.~3]{HK}.

\emph{Step 2: $P_i$ in terms of $\theta$ and $Q_i$.} Let $d>0$ and $\tau_->0$, and put
$\theta=\tau_-/\tau_+$, a number in $(0,1]$. Dividing the condition of Lemma~\ref{lem:duality} by $\tau_+$ gives,
for every index $i$,
\[
P_i(j)=\theta\,Q_i(j)\qquad(1\le j\le m).
\]
The sum over these $j$ gives $1-P_i(0)=\theta\,(1-Q_i(0))$, so
\[
P_i(0)=1-\theta+\theta\,Q_i(0).
\]

\emph{Step 3: $\overline P$ is the distribution of $X_J0_{J^c}$.} Let $X$ be a random vector with
distribution $\overline Q$, and let $J$ be a random subset of $\{1,\dots,n\}$, independent of $X$, that
contains each index independently with probability $\theta$.

Under $\overline Q$ the entries $X_i$ are
independent with distributions $Q_i$, and the events $i\in J$ are independent of each other and of $X$.
The entries of $X_J0_{J^c}$ are therefore independent.

The entry $i$ of $X_J0_{J^c}$ is $X_i$ with probability $\theta$ and $0$ with probability $1-\theta$. It
takes a value $j\ge1$ with probability $\theta\,Q_i(j)$ and the value $0$ with probability
$1-\theta+\theta\,Q_i(0)$, which are $P_i(j)$ and $P_i(0)$ by Step~2. Hence $X_J0_{J^c}$ has the
distribution $P_1\otimes\dots\otimes P_n=\overline P$, and $\E_{\overline P}G=\E G(X_J0_{J^c})$.

\emph{Step 4: $d\le2r+1$ when $\tau_->0$.} Since $\tau_-=\theta\tau_+$,
\[
\tau_+\E_PG-\tau_-\E_QG
=\tau_+\bigl(\E_PG-\E_{\overline P}G\bigr)-\tau_-\bigl(\E_QG-\E_{\overline Q}G\bigr)
+\tau_+\bigl(\E_{\overline P}G-\theta\,\E_{\overline Q}G\bigr).
\]
By Lemma~\ref{lem:halving} the first two terms have absolute values at most $2r\tau_+$ and $2r\tau_-$.
By Step~3 and Lemma~\ref{lem:thinning} with $\overline Q$ in place of $Q$, the third has absolute value at most
$\tau_+(1+\theta)=\tau_++\tau_-$.

Lemma~\ref{lem:duality} gives the equality below and $\tau_++\tau_-\le1$, so
\[
d=\abs{\tau_+\E_PG-\tau_-\E_QG}\le2r\tau_++2r\tau_-+(\tau_++\tau_-)=(2r+1)(\tau_++\tau_-)\le2r+1,
\]
where the first inequality is the triangle inequality for the three terms.

\emph{Step 5: exponents at most $m$.} By Steps~1 and~4, $d\le2r+1$ when $d>0$, so $d\le2r+1$ in
every case. A function of $W$ at distance $d$ from $G$ gives numbers $\alpha_i(j)$, $1\le i\le n$,
$1\le j\le m$, such that for every $e\in\Omega$
\begin{equation}\label{eq:m-bound}
\Bigl\lvert G(e)-\sum_{i\,:\,e_i\ge1}\alpha_i(e_i)\Bigr\rvert\le2r+1.
\end{equation}

\emph{Step 6: all exponents.} The numbers $\alpha_i(j)$ of Step~5 depend on $m$, and we write
$\alpha_i^{(m)}(j)$ for them.

At the vector with entry $j$ at the index $i$ and zeros elsewhere,
\eqref{eq:m-bound} reads
\[
\abs{f(p_i^{\,j})-\alpha_i^{(m)}(j)}\le2r+1\qquad\text{for }m\ge j.
\]
For each pair
$(i,j)$ the sequence $\bigl(\alpha_i^{(m)}(j)\bigr)_{m\ge j}$ is therefore bounded.

The pairs $(i,j)$ form a countable set, so a diagonal choice gives an infinite set $I$ of positive
integers such that $\alpha_i^{(m)}(j)$ converges as $m\to\infty$ in $I$, for every pair $(i,j)$.
Let $\alpha_i(j)$ be the limit, and let $h$ be the function \eqref{eq:additive-S} with these
numbers, which is additive on $S$. The proof of Theorem~1.9 of the corrigendum also passes from finitely many integers to all integers, by the
compactness of a product of intervals \cite[pp.~89--90]{K11}.

Let $x=\prod_ip_i^{e_i}\in S$. For every $m\in I$ with $m\ge\max_ie_i$ the vector
$e=(e_1,\dots,e_n)$ lies in $\Omega$ with $G(e)=f(x)$, and inequality \eqref{eq:m-bound} at $e$ reads
\[
\Bigl\lvert f(x)-\sum_{i\,:\,e_i\ge1}\alpha_i^{(m)}(e_i)\Bigr\rvert\le2r+1.
\]
As $m\to\infty$ in $I$ the sum converges to $\sum_{i\,:\,e_i\ge1}\alpha_i(e_i)=h(x)$, so
$\abs{f(x)-h(x)}\le2r+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:n-primes}, second statement]
Let $n\ge2$ and $B=\{p_1,\dots,p_n\}$. The restriction of $f_B$ to $S$ satisfies
$\abs{f_B(xy)-f_B(x)-f_B(y)}\le1$ for all coprime $x,y\in S$ by Lemma~\ref{lem:defect}.

A function $h$ additive on $S$ is of the form
\eqref{eq:additive-S}, and by Lemma~\ref{lem:additive}, with $\alpha(p_i,j)=\alpha_i(j)$ and
$\alpha(p,j)=0$ for the primes $p$ outside $B$, the function $h$ extends to an additive function on $\N$.
The $2n$ integers of Proposition~\ref{prop:lower} lie in $S$, so the proposition, applied to
the extension, gives $\sup_{x\in S}\,\abs{f_B(x)-h(x)}\ge\log_2n=\max(1,\log_2n)$.

Let $n=1$. The constant function $1$ on $S$ satisfies the inequality of the statement, since $1-1-1=-1$. Every function
$h$ additive on $S$ has $h(1)=0$, so $\sup_{x\in S}\,\abs{1-h(x)}\ge1=\max(1,\log_21)$.
\end{proof}

\section{The multiplicative case and three statements of Kochanek's 2009 paper}\label{sec:mult}

For a multiplicative function $\psi\colon\N\to\C\setminus\{0\}$ the real function $\ln\,\abs\psi$ is
additive, because $\abs{\psi(xy)}=\abs{\psi(x)}\,\abs{\psi(y)}$ for coprime $x,y$. The proof of Theorem~3 of
Kochanek's 2008 paper takes the logarithm of the modulus of a function with (M) and obtains a function with
\eqref{eq:almost} for the constant $-\ln(1-\eps)$ in place of $\eps$ \cite[p.~97]{K08}.

\begin{proof}[Proof of Theorem~\ref{thm:mult}]
\emph{Step 1: the quotients.} For coprime $x,y$ the quotient $g(xy)/(g(x)g(y))$ equals
$(1+\eps)^{\Delta_f(x,y)}$, and $-1\le\Delta_f(x,y)\le1$ by Theorem~\ref{thm:main}. The quotient
therefore lies between $1/(1+\eps)$ and $1+\eps$. The quotient minus $1$ lies between
$-\eps/(1+\eps)$ and $\eps$, and has absolute value at most $\eps$ because $\eps/(1+\eps)\le\eps$.

\emph{Step 2: an additive function from $\psi$.} Let $\psi\colon\N\to\C\setminus\{0\}$ be multiplicative and suppose
that $\abs{g(x)/\psi(x)}\le R$ and $\abs{\psi(x)/g(x)}\le R$ for all $x\in\N$, with a finite number
$R$. The function $h=\ln\,\abs\psi/{\ln(1+\eps)}$ is additive. Since $g(x)=(1+\eps)^{f(x)}$ is positive, the
logarithms of the two bounds are
\[
f(x)\ln(1+\eps)-\ln\,\abs{\psi(x)}\le\ln R,\qquad\ln\,\abs{\psi(x)}-f(x)\ln(1+\eps)\le\ln R,
\]
and dividing by $\ln(1+\eps)>0$ gives
\[
\abs{f(x)-h(x)}\le\frac{\ln R}{\ln(1+\eps)}\qquad\text{for all }x\in\N.
\]
This bound contradicts Theorem~\ref{thm:main}, so the supremum of the statement is infinite.
\end{proof}

For a function $g$ with Kochanek's hypothesis (M), the multiplicative function $\psi$ of
\cite[Theorem~2.2]{K09} satisfies $\abs{g/\psi-1}\le\delta(\eps)$ and
$\abs{\psi/g-1}\le\delta(\eps)$, hence
$\abs{g/\psi}\le1+\delta(\eps)$ and $\abs{\psi/g}\le1+\delta(\eps)$ on $\N$. The first inequality of
Theorem~\ref{thm:mult} is (M), so the function $g=(1+\eps)^f$ of that theorem satisfies (M) and has
no such $\psi$, for every $\eps\in(0,1)$.

Theorem~\ref{thm:main} contradicts \cite[Theorem~1.5]{K09}, whose proof applies
\cite[Proposition~1.4]{K09}. In our notation, and with the constant $K<45$ of the theorem of Kalton
and Roberts, the proposition reads as follows.
\begin{quote}
Let $\Gamma$ be a finite set
that is the union of nonempty pairwise disjoint sets, its parts, and let $\mathcal T$ be the
family of the sets $T\subseteq\Gamma$ that contain at most one element of each part. If
$\nu\colon\mathcal T\to\R$ satisfies $\abs{\nu(T\cup T')-\nu(T)-\nu(T')}\le\eps$ for all disjoint
$T,T'\in\mathcal T$ with $T\cup T'\in\mathcal T$, then there is $\mu\colon\mathcal T\to\R$ with
$\mu(T\cup T')=\mu(T)+\mu(T')$ for all such $T,T'$ and $\abs{\nu(T)-\mu(T)}\le K\eps$ for all
$T\in\mathcal T$.
\end{quote}

\begin{proposition}\label{prop:set-function}
Let $B=\{p_1,\dots,p_n\}$ be a set of $n$ primes, and let $\Gamma$ be the set of the prime powers
$p_i^{\,j}$ with $1\le i\le n$ and $1\le j\le n$, with the $n$ parts
$\{p_i^{\,j}:1\le j\le n\}$, $1\le i\le n$. Let $\mathcal T$ be the family of the sets
$T\subseteq\Gamma$ that contain at most one element of each part, and put
$\nu(T)=f_B\bigl(\prod_{q\in T}q\bigr)$ for $T\in\mathcal T$. Then
$\abs{\nu(T\cup T')-\nu(T)-\nu(T')}\le1$ for all disjoint $T,T'\in\mathcal T$ with
$T\cup T'\in\mathcal T$, and every $\mu\colon\mathcal T\to\R$ with $\mu(T\cup T')=\mu(T)+\mu(T')$
for all such $T,T'$ satisfies $\max_{T\in\mathcal T}\,\abs{\nu(T)-\mu(T)}\ge\log_2n$.
\end{proposition}

\begin{proof}
\emph{Step 1: sets and integers.} The map that sends a set $T\in\mathcal T$ to its product
$\prod_{q\in T}q$ is a bijection of $\mathcal T$ onto the set of the integers $\prod_ip_i^{e_i}$ with $0\le e_i\le n$. The exponent $e_i$ of the
product of $T$ is $j$ when $p_i^{\,j}$ lies in $T$, and $0$ when $T$ has no element of the $i$th part.

For $T,T'\in\mathcal T$, if a part contains an element $q$ of $T$ and an element $q'$ of $T'$, then
the prime of the part divides both products. In this case either $q=q'$ and the sets $T$ and $T'$ have a
common element, or $q\ne q'$ and $T\cup T'$ contains two elements of the part.

If no part contains an
element of $T$ and an element of $T'$, then $T$ and $T'$ are disjoint, $T\cup T'$ lies in
$\mathcal T$, and the two products are coprime. Hence $T$ and $T'$ are disjoint with
$T\cup T'\in\mathcal T$ exactly when their products are coprime, and the product of $T\cup T'$ is
then the product of the two products.

\emph{Step 2: the first claim.} Let $T,T'\in\mathcal T$ be disjoint with $T\cup T'\in\mathcal T$, and
let $x$ and $y$ be their products. By Step~1 the integers $x$ and $y$ are coprime and
\[
\nu(T\cup T')-\nu(T)-\nu(T')=f_B(xy)-f_B(x)-f_B(y)=\Delta_{f_B}(x,y),
\]
a number of absolute value at most $1$ by Lemma~\ref{lem:defect}.

\emph{Step 3: the second claim.} Let $\mu$ be as in the second claim. The pair $T=T'=\emptyset$
gives $\mu(\emptyset)=0$. Every subset of a set of $\mathcal T$ lies in $\mathcal T$, so
$\mu(T)=\mu(T\setminus\{q\})+\mu(\{q\})$ for $q\in T$, and induction on $\abs T$ gives
$\mu(T)=\sum_{q\in T}\mu(\{q\})$.

By Lemma~\ref{lem:additive} there is an additive function $h$ on $\N$ with
$h(p_i^{\,j})=\mu(\{p_i^{\,j}\})$ for $1\le i,j\le n$. The elements of a set $T\in\mathcal T$ are the
prime powers $p^{v_p(x)}$ of its product $x$, so \eqref{eq:additive-formula} gives
$h(x)=\sum_{q\in T}h(q)=\mu(T)$, and $\nu(T)=f_B(x)$ by definition.

The $2n$ integers of Proposition~\ref{prop:lower} have all their exponents between $1$ and $n$, so
each of them is the product of a set of $\mathcal T$. Proposition~\ref{prop:lower} for the additive
function $h$ therefore gives a set $T\in\mathcal T$ with $\abs{\nu(T)-\mu(T)}\ge\log_2n$.
\end{proof}

For $n=2^{45}$ the lower bound $\log_2n$ of Proposition~\ref{prop:set-function} is $45>K$, so the conclusion of \cite[Proposition~1.4]{K09} fails for this $\nu$ with $\eps=1$. The proof of Theorem~1.5 \cite[p.~136]{K09}, carried out for the function $f_B$ and the $2n$ integers of
Proposition~\ref{prop:lower}, forms the set $\Gamma$ with its parts, the family $\mathcal T$ and the
function $\nu$ of Proposition~\ref{prop:set-function}.

For every $f\colon\N\to\R$ that satisfies \eqref{eq:almost} and $\abs{f(x)-f(y)}\le2\eps$ for all
$x,y\in\N$ with the same prime divisors, Theorem~1.9 of \cite{K11} gives an additive function
$h$ with $h(p^j)=h(p)$ for all primes $p$ and all $j\ge1$ and with $\abs{f(x)-h(x)}\le K^*\eps$ for
all $x\in\N$, where $K^*\le89/2$ is an absolute constant.

The function
$f=\sum_{k\ge1}2^{-k}f_{B_k}^*$ of the proof of Theorem~\ref{thm:main} satisfies \eqref{eq:almost} with
$\eps=1$.

Step~3 of the proof of Theorem~\ref{thm:main} gives $f=2^{-k}f_{B_k}^*$ at the integers $u_j$ and $z_s$ of
Proposition~\ref{prop:lower} for the set $B_k$ of $n_k=2^{4^k}$ primes. These $2n_k$ integers have the same prime divisors,
and $\omega_{B_k}$ takes the value $n_k$ at each of them, so by \eqref{eq:phiB} the function
$f_{B_k}^*-f_{B_k}$ is constant on them.

By Step~1 of the proof of Proposition~\ref{prop:lower},
$f_{B_k}(u_j)=-1$ and $f_{B_k}(z_s)=2\log_2n_k-1$,~so
\[
f(z_s)-f(u_j)=2^{-k}\bigl(f_{B_k}(z_s)-f_{B_k}(u_j)\bigr)=2^{-k}\cdot2\log_2n_k=2^{k+1}.
\]
The function $f$ therefore violates the second hypothesis of \cite[Theorem~1.9]{K11} for every
$\eps\ge0$, since $k$ is arbitrary.

\end{document}